\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{143650}\definecolor{teal}{HTML}{006461}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={Sharp sign stability for two branches measured in a common norm},pdfauthor={Atsuo Sadahiro}]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\N}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}\newcommand{\eps}{\varepsilon}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\sub}[1]{\subsection[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\small\color{teal} Q-SPACE CORE \quad / \quad PAPER 2 \hfill v1 \quad 27 DECEMBER 2026}
\par\noindent{\color{teal}\rule{\linewidth}{1.1pt}}
\vspace{6mm}

\noindent{\LARGE\bfseries\color{ink} Sharp sign stability for two branches\\[3pt] measured in a common norm\par}
\vspace{4mm}
\noindent{\large Atsuo Sadahiro}\quad\href{https://orcid.org/0009-0007-0245-0426}{\small ORCID 0009-0007-0245-0426}
\vspace{5mm}

\noindent\textbf{Abstract.}
Two analytic branches can agree through fourth order in a common observation radius and still change order when the norm varies. We seek the largest interval on which every admissible norm preserves a strict comparison. The norms preserve the cubic and quartic terms and satisfy a curvature bound on their dual balls. At the threshold for fifth-order cancellation we compute three further coefficients. A negative first nonzero coefficient gives a linear, square-root or cube-root law, with its sharp constant. The proof reduces the comparison to three support points whose directions approach one another at two rates. A scalar quadratic and a distance to an interval determine the higher coefficients. When the branches vary with scale, an explicit example reverses the fixed-parameter sign prediction. We also give two-sided numerical bounds for finite-scale minima.


\sect{The comparison problem}
Suppose two optimization procedures produce observations $Y_i(q)$ and improvements $V_i(q)$, where $i=J,G$ and $q>0$ is local to each procedure. A comparison at a common observed distance generally uses different values of $q$. Even a norm that preserves two leading coefficients can change the ordering. We seek an interval on which \emph{every} permitted norm gives the same strict order.

Our motivating example comes from comparing an additive score with a scaled ratio in an optimal recovery problem with an unknown noise radius \cite{p1}. The results below take the two branches as input. They do not require the original optimization problems to have unique optimizers.

Strong convexity of sets and its support-function characterization are classical \cite{pol}. Luner and Grimmer \cite{lg} give interpolation conditions for boundary points and normals. We use their strong-convexity setting with antipodal data and no independent diameter bound. Our question concerns the singular limit of this interpolation problem. Two directions separate at order $q^2$ while both move away from a third at order $q$. This two-scale limit determines the correction in \eqref{seven}. Theorem~\ref{eightthm} classifies the resulting radii. Proposition~\ref{uniform} treats varying separation.
\newpage
\sect{Matching the values}
Work in a finite-dimensional Euclidean space. Assume analytic expansions
\begin{align*}
Y_i(q)&=kq+b_2q^2+b_{3,i}q^3+O(q^4),\\
V_i(q)&=2cq^3+V_4q^4+V_{5,i}q^5+O(q^6),
\end{align*}
where $c>0$ and $\kappa=\N{k}>0$. Write $n=k/\kappa$ and suppose
\[
(I-nn^\top)b_2/\kappa=bf,\qquad b>0,\quad \N f=1 .
\]
For $H\ge1$ consider the class $\mathcal S_H$ of norms $S$ such that
\begin{equation}\label{class}
S(n)=1,\qquad \ip{\nabla S(n)}f=0,\qquad H\N{\cdot}-S\ \text{is convex}.
\end{equation}
The last condition bounds the radii of curvature of the dual body in the support-function sense. It allows changes of second derivative. Both summands are differentiable off zero since their subdifferentials sum to a singleton. Section~\ref{interp} gives uniform gradient bounds.

Write $r_i(q)=S(Y_i(q))$ and $F_i(r_i(q))=V_i(q)$. Uniformly for bounded $H$,
\[
r_i(q)=\kappa q+(n\cdot b_2)q^2+O(q^3),\qquad r_i'(q)=\kappa+O(q).
\]
Hence the cubic and quartic coefficients of $F_i$ agree with those obtained in the Euclidean norm. The first possible difference is of order five. In fact, writing $b_n=n\cdot b_2$, the two common coefficients are
\[
C_3=\frac{2c}{\kappa^3},\qquad C_4=\frac{V_4}{\kappa^4}-\frac{6c b_n}{\kappa^5}.
\]

Let $p=p(q)>0$ solve $V_J(p)=V_G(q)$. Taking real cube roots before inversion gives an analytic function
\[
p=q+t_0 q^3+O(q^4),\qquad t_0=(V_{5,G}-V_{5,J})/(6c).
\]
Set $X=Y_J(p)$ and $Y=Y_G(q)$. Monotonicity gives the exact identity
\begin{equation}\label{sign}
\operatorname{sgn}\big(F_J(r_G(q))-F_G(r_G(q))\big)
=\operatorname{sgn}\big(S(Y)-S(X)\big).
\end{equation}
Define the normalized minimum and the uniform sign radius by
\begin{align}
Z(H,q)&=\min_{S\in\mathcal S_H}\frac{S(Y)-S(X)}{q^3},\label{Z}\\
R(H)&=\sup\big(\{0\}\cup\{Q\in(0,Q_0]: Z(H,q)>0\ \text{for all }0<q\le Q\}\big).
\end{align}
Here $Q_0$ is fixed and small enough for both inversions near the critical $H$ below. The minimizing norm may vary with $q$. For a fixed norm the value gap in \eqref{sign} equals the radius gap times $(6c/\kappa+O(q))q^2$, by the mean value theorem. This explains the fifth-, sixth- and seventh-order terminology for the constant, linear and quadratic terms in \eqref{Z}.
\newpage
\sect{The sharp coefficients}
Use the following expansions to define the data of the theorem:
\begin{align}
D(q)&=(Y-X)/q^3=An-ae+jf+qD_1+q^2D_2+O(q^3),\label{D}\\
u_c&=(X+Y)/\N{X+Y}=n+qbf+q^2(C-b^2n/2)+O(q^3).\label{uc}
\end{align}
We assume $A,a>0$, with $n,e,f$ orthonormal. In particular $e$ points opposite to the projection of $D(0)$ onto $\{n,f\}^{\perp}$. The vector $C$ is perpendicular to $n$. The data use observations through degree five and values through degree seven. Define
\[
W=A/a,\quad H_*=1+W^2,\quad g=n+We,\quad l=a/(2\kappa),
\]
\[
F=f\cdot D_1,\quad T=(I-nn^\top-ee^\top-ff^\top)D_1,\quad
C_e=e\cdot C,\quad C_f=f\cdot C .
\]
\begin{theorem}\label{main}
At the threshold $H=H_*$, one has $Z(H,q)=qJ_6+q^2E+o(q^2)$, where
\begin{equation}\label{six}
J_6=g\cdot D_1+Hb\min(j,0).
\end{equation}
With $\clip_{[L,U]}(s)=\max(L,\min(s,U))$, set
\begin{equation}\label{opt}
t_*=\begin{cases}
Hb,&j<0,\\
\clip_{[0,Hb]}\big((2Hb-2WF/a)/3\big),&j=0,\\
0,&j>0.
\end{cases}
\end{equation}
Then
\begin{equation}\label{seven}
\begin{aligned}
E={}&g\cdot D_2-\frac{W}{2a}\N T^2+H\min(j,0)C_f
-\frac{aH}{2}(C_e-l/2)\\
&+t_*F-\frac{a}{2W}\big(2Hb t_*-\tfrac32 t_*^2-Hb^2/2\big).
\end{aligned}
\end{equation}
As $\eps=H_*-H\downarrow0$ and $q\downarrow0$ jointly,
\begin{equation}\label{joint}
Z(H,q)=\frac{a^2}{2A}\eps+qJ_6+q^2E+o(\eps+q^2).
\end{equation}
\end{theorem}
When $j=0$, the leading separation has no component in the direction of the common transverse motion. The minimizing $t_*$ can then lie strictly inside the interval. For example, with $H=2$, $a=b=W=1$ and $F=0$, the minimum occurs at $4/3$. Choosing only between $0$ and $2$ misses the minimum.

The lower bound averages two supports along the segment joining $X$ and $Y$. A matching triple of supports attains the bound through second order. Section 7 transfers the expansion to moving $H$.
\newpage
\sub{Sharp radii for fixed branches}
Write $\lambda=a^2/(2A)$ and $\eps=H_*-H$. The radius is in the parameter $q$ of branch $G$. It guarantees the sign simultaneously for all admissible norms, even if the minimizing norm changes with $q$.

\begin{theorem}[Radius classification]\label{eightthm}
Under the hypotheses of Sections 2--3 there is a finite $J_8$, determined by the matched observations through degree six, such that
\begin{equation}\label{octic}
 Z(H,q)=\lambda\eps+qJ_6+q^2 E+q^3 J_8+
 o(q^3)+O(q|\eps|+\eps^2).
\end{equation}
Let $c_k$ be the first nonzero coefficient in $(J_6,E,J_8)$, indexed from $k=1$. If $c_k<0$, then as $H\uparrow H_*$,
\[
 \boxed{\displaystyle R(H)\sim
 \left(\frac{\lambda}{-c_k}\right)^{1/k}\eps^{1/k}.}
\]
If $c_k>0$, the sign persists on a fixed positive interval including at criticality. If all three coefficients vanish, $R(H)/\eps^{1/3}\to\infty$.
\end{theorem}

\begin{center}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{lll}
\toprule
First deciding term & Negative coefficient & Derivation\\ \midrule
$qJ_6$ & Linear & Theorem~\ref{main}, Corollary~\ref{radius}\\
$q^2 E$ & Square root & Theorem~\ref{main}, Corollary~\ref{radius}\\
$q^3 J_8$ & Cube root & Appendix~\ref{eighth}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Computing the third coefficient.} For $j=0$ use Proposition~\ref{explicit}, a derivative of a quadratic minimum over a fixed interval. For fixed $j\ne0$ use Theorem~\ref{nz}, a coefficient extraction and a distance to an interval. The existence argument in Appendix B is independent of the detailed construction in Appendix C.

\paragraph{When the branches vary.} The assumption of fixed $j$ matters even for the second coefficient. If the $f$ component of $D$ is comparable to $q$, its ratio to $q$ enters a constrained quadratic before minimization. Appendix D gives a uniform estimate and an example where substituting a moving separation into the fixed-sign expansion predicts the wrong sign. This distinction concerns variation of the input branches. It is separate from uniformity in the choice of norm.

\paragraph{Proof dependencies.} Section 7 establishes the first two cases. Appendix A bounds the error needed in Appendix B, which completes the proof of Theorem~\ref{eightthm}.
\newpage
\sect{Interpolation by supporting balls}\label{interp}
For a norm $S$, let $K=\{z:z\cdot x\le S(x)\ \forall x\}$ be its dual unit ball. Equivalently $(-z,1)$ belongs to the nonnegative dual cone of the epigraph of $S$. Write $g_u=\nabla S(u)$ on the Euclidean unit sphere. Convexity in \eqref{class} gives
\begin{equation}\label{ball}
S(x)\le H\N x+(g_u-Hu)\cdot x,\quad
K\subseteq\overline B(g_u-Hu,H).
\end{equation}
This is the support characterization of an intersection of equal-radius balls \cite{pol}. Inserting $-g_u$ and $g_v$, and interchanging $u,v$ in the second inequality, gives
\begin{align}
\N{g_u}^2&\le H S(u),\quad \N{g_u-g_v}^2\le H(g_u-g_v)\cdot(u-v),\label{lip}\\
\N{g_u-g_v}^2/(2H)&\le (g_u-g_v)\cdot u\le H\N{u-v}^2/2.\label{normal}
\end{align}
The last upper bound follows by using the ball at $v$. These estimates imply the uniform bounds used in Section 2, since $\N{g_n}\le\sqrt H$.

\begin{lemma}[Symmetric interpolation]\label{balls}
Let $u_0=n$, $u_+=X/\N X$, $u_-=Y/\N Y$. Three vectors $G_i$ occur as the corresponding supports of some $S\in\mathcal S_H$ if and only if $G_0\cdot n=1$, $G_0\cdot f=0$ and
\begin{equation}\label{interpineq}
\N{\sigma G_j-G_i+Hu_i}\le H
\quad(i,j\in\{0,+,-\},\ \sigma\in\{-1,1\}).
\end{equation}
\end{lemma}
\begin{proof}
Necessity follows from \eqref{ball}. For sufficiency intersect the six radius-$H$ balls with centers $\pm(G_i-Hu_i)$. Each contains every $\pm G_j$. Since each contains $\pm G_0$, its center has squared norm at most $H^2-\N{G_0}^2$. Thus the intersection has interior and its support function is a norm with the prescribed supports.

At a support point $z$ with unit normal $u$, write $u=\sum\lambda_i v_i$ as a nonnegative combination of active unit ball normals. Indeed, separation from their cone would give a direction of increase, which can be perturbed toward the interior to enter all active balls. For any $x$ in the intersection, $2H v_i\cdot(x-z)\le-\N{x-z}^2$. Since $\sum\lambda_i\ge1$, this holds for $u$ too. Thus \eqref{ball} holds in every direction, giving a supporting linear minorant of $H\N{\cdot}-S$ at every point.
\end{proof}
This is the antipodal specialization of strong set interpolation \cite[Corollary 3.4, unrestricted diameter]{lg}. Projecting onto $\operatorname{span}(n,f,X,Y)$ preserves the objective and feasibility. Thus \eqref{Z} is a compact minimization with at most 12 scalar variables and 15 nontrivial ball constraints.
\newpage
\sect{A lower bound from paired supports}
Throughout this section and the next take $H=H_*$. Let $P$ project onto $\{n,f\}^\perp$. On the segment from $X$ to $Y$ take two points at the same fractional distance $x/l$ from the midpoint toward $X$ and $Y$, respectively, with $0\le x\le l$. Their unit directions are
\[
u_\pm(x)=n+qbf+q^2\{C-b^2n/2\pm x(e-jf/a)\}+O(q^3).
\]
This follows by normalizing the midpoint plus or minus $(x/l)(X-Y)/2$. All remainders below are uniform in $x$. Put $y=(g_{u_+}+g_{u_-})/2$. Integration along the segment gives
\[
\frac{S(Y)-S(X)}{q^3}=\frac1l\int_0^l y\cdot D(q)\,dx.
\]
The ball at $u_-$ contains $-g_{u_+}$. Squaring gives the key inequality
\begin{equation}\label{pair}
\N y^2\le H y\cdot u_- .
\end{equation}
Write $y\cdot n=1-q^2r$ and $y\cdot f=qt$. By \eqref{normal}, $r$ is bounded and nonnegative. For $u=u_\pm$ and $h=g_u-g_n$, \eqref{lip} yields
\[
\N{h-H(u-n)/2}\le H\N{u-n}/2.
\]
Since $g_n\cdot f=0$ and $b>0$, the $f$ components give
\begin{equation}\label{tbound}
-O(q^3)\le qt\le Hqb+Hq^2 C_f+O(q^3).
\end{equation}
Here $\N{u-n}=f\cdot(u-n)+O(q^3)$ since the orthogonal part is $O(q^2)$. Averaging $h\cdot u\ge\N h^2/(2H)$ and using convexity of squared length gives
\begin{equation}\label{rbound}
r\le bt-t^2/(2H)+O(q).
\end{equation}

First \eqref{pair} gives $\N{Py}\le W+O(q^2)$. To prove a uniform lower bound through order two, consider any potentially violating sequence of $q,x,S$, with $y\cdot D\le qJ_6+O(q^2)$. Then $Py\to We$, since the leading term is $A-a e\cdot Py$. In fact $\N{Py-We}=O(q)$: the deficit $a(W-e\cdot Py)$ dominates a positive multiple of $\N{Py-We}^2$ up to $O(q^2)$, and the linear perturbation is bounded by $q\N{D_1}\N{Py-We}$. The remaining term $qj t$ is bounded below by $qHb\min(j,0)-O(q^2)$. Consequently $t\to Hb$ for $j<0$ and $t\to0$ for $j>0$. If $j=0$, pass to any convergent subsequence of $t$.

\newpage
\sub{The scalar minimization}
Expanding \eqref{pair} along this sequence yields
\begin{align*}
\N{Py}^2&\le W^2+q^2 U+o(q^2),\\
U&=(2-H)r+Hbt-Hb^2/2-t^2+HW(C_e-x).
\end{align*}
The term $-HWx$ retains the separation of the paired directions. The other factor in $Py\cdot PD\ge-\N{Py}\N{PD}$ has expansion
\[
\N{PD}=a-q e\cdot D_1+q^2\left(\frac{\N T^2}{2a}-e\cdot D_2\right)+O(q^3).
\]
Adding the $n$ and $f$ components, using \eqref{tbound} for $jqt$, gives
\begin{align}
y\cdot D&\ge qJ_6+q^2\left[g\cdot D_2-\frac W{2a}\N T^2
 +H\min(j,0)C_f\right.\nonumber\\
&\hspace{40mm}\left.{}+tF-Ar-\frac a{2W}U\right]+o(q^2).
\label{ysum}
\end{align}
The coefficient of $r$ is $-aH/(2W)$, so we can substitute its upper bound \eqref{rbound}. The terms depending on $t$ are now
\[
\Psi(t)=tF-\frac a{2W}(2Hbt-\tfrac32 t^2-Hb^2/2).
\]
For $j=0$ its second derivative is $3a/(2W)>0$, hence the constrained minimum is given by \eqref{opt}. For the other signs the limit of $t$ is already fixed. The sequence argument proves the lower bound uniformly before integration: any failure by a fixed multiple of $q^2$ would give a violating sequence and then a contradicting subsequence. Averaging replaces $x$ by $l/2$ and proves the lower half of \eqref{seven}.

\sub{Why the center direction matters}
Using only the ball at the midpoint would discard the term $-HWx$. In the lower bound this would lose $aHl/4$. To prove this contribution is sharp, the two endpoint supports must have different $e$ components. Their difference also contributes to the objective through its component along $u_c$. Both contributions will be needed.

\sect{Constructing a matching norm}
We construct the data in Lemma~\ref{balls} directly. The slack parameters below allow strict inequalities without changing the coefficient of $q^2$. For $j\ne0$ fix $t=t_*$. For $j=0$ first fix any $0<t<Hb$.

\newpage
\sub{A feasible triple}
In this section set
\[
r=bt-t^2/(2H),\quad k'=-WT/a,\quad v=q^{1/4},\quad L=1+|H-2|/(2W),
\]
\[
z=\frac{(2-H)r+Hbt-Hb^2/2-t^2+HWC_e-\N{k'}^2}{2W}.
\]
For $s=\pm1$ write $c_s=C_f-sjl/a$ and set
\begin{align*}
G_0&=n+(W-qv^3)e+qk',\\
G_s&=n_s n+\big[W+q^2(z+Hl\min(0,s)-Lv)\big]e+qk'+f_s f.
\end{align*}
Choose $f_s$ and $\bar n=(n_++n_-)/2$ from the following table.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lll}
\toprule
Case & $f_s$ & $\bar n$\\ \midrule
$j<0$ & $Hqb+q^2(Hc_s-v)$ & $1-q^2r+q^3(bv/2-HbC_f)$\\
$j>0$ & $q^2v$ & $1-q^3bv/2$\\
$j=0$ & $qt$ & $1-q^2(r-v)$\\
\bottomrule
\end{tabular}
\end{center}
The remaining difference $n_+-n_-$ is determined by
\begin{equation}\label{mid}
u_c\cdot(G_+-G_-)=q^4(Hl^2/2-v).
\end{equation}
This is possible since $u_c\cdot n\to1$. The base equalities are exact.

\paragraph{Antipodal constraints.}
For $\sigma=-1$ write $y_{is}=(G_i+G_s)/2$ and check
$H y_{is}\cdot u_i-\N{y_{is}}^2\ge0$. If either index is zero, the reduction $qv^3$ in the base $e$ component gives a positive leading term of at least $Wq^{7/4}$, with remaining terms $O(q^2)$. For two endpoint indices $i,s\in\{-1,1\}$, expansion and the definition of $z$ give the slack divided by $q^2$ as
\begin{align*}
&HWl[i-\min(0,i)-\min(0,s)]\\
&\qquad +2WLv+\mathbf{1}_{\{j=0\}}(H-2)v+O(q).
\end{align*}
The bracket is nonnegative for each ordered pair. The sum of the two terms in $v$ is at least $2Wv$ by construction. This verifies all nine antipodal inequalities.

\paragraph{Base-to-endpoint constraints.}
For $h_s=G_s-G_0$ the two positive-sign inequalities require
\[
\N{h_s}^2/(2H)\le \min(1-n_s,u_s\cdot h_s).
\]

\newpage
For $j<0$, \eqref{mid} gives
\[
1-n_s=q^2r+q^3(Hbc_s-bv/2)+O(q^4).
\]
The squared-length term is $q^2r+q^3(Hbc_s-bv)+O(q^{7/2})$. Also $u_s\cdot h_s=q^2r+q^3(Hbc_s-bv/2)+O(q^{7/2})$. Thus both slacks are $bq^3v/2+O(q^{7/2})$. For $j>0$ the same slacks follow from $1-n_s=q^3bv/2+O(q^4)$ and $\N{h_s}^2=O(q^{7/2})$. For $j=0$ they are
\[
q^2(bt-t^2/H-v)+o(q^2),\qquad q^2v+O(q^{11/4}),
\]
respectively. The assumption $0<t<Hb$ makes the first positive for small $q$.

\paragraph{Between the endpoints.}
Put $h=G_+-G_-$, $d=e-jf/a$ and $d'=e-\mathbf{1}_{\{j<0\}}2jf/a$. Then $h=Hlq^2d'+O(q^3)$ and $u_\pm=u_c\pm l q^2d+O(q^3)$. Since $d\cdot d'-\N{d'}^2/2=1/2$, \eqref{mid} implies
\[
\min(-u_-\cdot h,u_+\cdot h)-\N h^2/(2H)=q^4v+O(q^5)>0 .
\]
This verifies the two remaining constraints.

\sub{Value of the construction}
Lemma~\ref{balls} realizes the triple. With $\bar G=(G_++G_-)/2$ the exact normalized radius difference is
\begin{equation}\label{achieve}
\bar G\cdot D-\frac{\N{(X+Y)/2}}{q^3}\,u_c\cdot(G_+-G_-).
\end{equation}
The $-Hl/2$ in the second-order $e$ component of $\bar G$ contributes $aHl/2$. The last term of \eqref{achieve} subtracts $\kappa Hl^2/2=aHl/4$ at the same order. Their difference is precisely the paired-direction contribution. Further,
\[
k'\cdot T+\frac{a}{2W}\N{k'}^2=-\frac{W}{2a}\N T^2.
\]
Substitution in \eqref{achieve} now gives \eqref{seven} with $t$ in place of $t_*$. Terms involving $v$ are $o(q^2)$ in this objective. If $j=0$ and $t_*$ is an endpoint, take the upper limit as $q\downarrow0$ at fixed interior $t$, then let $t\to t_*$. This proves equality through second order for every sign of $j$ and every $C_e$.

\newpage
\sect{Moving the curvature bound}
For fixed $q$, $H\mapsto Z(H,q)$ is convex. Indeed a convex combination of norms feasible at two bounds is feasible at the corresponding convex combination of bounds, and the objective is linear in the norm.

In a fixed neighborhood of $H_*>1$, the gradient bound and the segment formula give
\begin{equation}\label{limit}
Z(H,q)=A-a\sqrt{H-1}+O(q)
\end{equation}
uniformly. To see this, $g_n\cdot f=0$ and $\N{g_n-n}\le\sqrt{H-1}$ give the lower bound. The extreme support $n+\sqrt{H-1}\,e$ satisfies the base antipodal constraint with equality. Using just the two base balls in the proof of Lemma~\ref{balls} realizes it. This also establishes the asserted cancellation threshold.

The secant slope of $Z(\cdot,q)$ between $H$ and $H_*$ is bounded below by the slope between $H_*-s$ and $H$, and above by that between $H_*$ and $H_*+s$, for $s>H_*-H$. First take $(q,\eps)\to(0,0)$ at fixed small $s$ and then $s\downarrow0$. By \eqref{limit} both bounds tend to $-a^2/(2A)$. Combining this with the critical expansion proves \eqref{joint} and completes Theorem~\ref{main}.

\begin{corollary}[Sharp uniform radii]\label{radius}
Let $\lambda=a^2/(2A)$. For $H\uparrow H_*$ the following hold.
\begin{enumerate}
\item If $J_6<0$, then $R(H)\sim\lambda\eps/(-J_6)$.
\item If $J_6=0$ and $E<0$, then $R(H)\sim\sqrt{\lambda/(-E)}\sqrt{\eps}$.
\item If $J_6>0$, or $J_6=0$ and $E>0$, the sign persists on a fixed positive interval, including at $H_*$.
\item If $J_6=E=0$, then $R(H)/\sqrt{\eps}\to+\infty$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case set $q=s\eps$. The normalized minimum divided by $\eps$ tends uniformly on bounded $s$ intervals to $\lambda+sJ_6$. In the second case use $q=s\sqrt\eps$ to obtain $\lambda+s^2E$. Every smaller positive multiple than the first root gives positivity on the full preceding interval. At each larger multiple a minimizing norm violates the sign condition. The last two assertions follow from the same remainder estimate, using a fixed small interval in case 3 and arbitrary bounded $s$ in case 4.
\end{proof}
Appendix~\ref{rates} sharpens the error estimates in cases 1 and 2 and gives a cube-root lower bound in case 4. These are worst-case radii. The construction can vary with $q$ and does not imply that a single norm has a zero at the predicted scale.
\newpage
\sect{Examples and reproducibility}
\sub{A family with a square-root radius}
Let $n,e,f,z_4$ be orthonormal in $\R^4$, $V_J=V_G=q^3/3$, and set
\begin{align*}
D_0&=n-e+jf,\\
X&=qn+q^2f+q^3(C_e e-D_0/2),\\
Y&=X+q^3\{D_0+q[-2\min(j,0)n+Ff+k_1z_4]-4q^2 n\}.
\end{align*}
Here $p=q$, $A=a=b=\kappa=W=1$, $H_*=2$ and $J_6=0$. A direct substitution gives
\[
E=-\tfrac{13}{4}-C_e-\tfrac12 k_1^2+(F-2)t_*+\tfrac34 t_*^2.
\]
For $j=0$, $C_e=F=k_1=0$, the interior solution $t_*=4/3$ gives $E=-55/12$. The coefficient of $\sqrt{2-H}$ is $\sqrt{6/55}$.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrrrr}
\toprule
$j$ & $C_e$ & $F$ & $k_1$ & $t_*$ & $E$\\ \midrule
$-1$ & $-2$ & 0 & 0 & 2 & $-9/4$\\
$-1$ & $-1/2$ & 1 & 1 & 2 & $-9/4$\\
$-1$ & 0 & 0 & 0 & 2 & $-17/4$\\
1 & $-2$ & 0 & 1 & 0 & $-7/4$\\
1 & 1 & 2 & 0 & 0 & $-17/4$\\
0 & 0 & 0 & 0 & $4/3$ & $-55/12$\\
0 & 1 & 1 & 1 & $2/3$ & $-61/12$\\
0 & $-1$ & 3 & 0 & 0 & $-9/4$\\
0 & 0 & $-2$ & 1 & 2 & $-35/4$\\
\bottomrule
\end{tabular}
\end{center}
\noindent\textbf{Table 1.} Exact test values for three signs of the transverse separation.

For each row and $q\in\{10^{-16},10^{-24}\}$ we used $\eps=q^2$ and two further choices $\eps=-2Eq^2/\alpha^2$ with $\alpha=0.99,1.01$. The auxiliary script constructs supports at the actual bound $2-\eps$ and checks the 15 inequalities with 768-bit ball arithmetic. All 810 squared slacks were strictly positive. At the two factors, the constructed differences had positive and negative signs, respectively, in all 18 pairs. A positive feasible value alone gives no lower bound on the minimum. The uniform conclusion follows from the proof.

\paragraph{Additional checks.} At $q=10^{-24}$ we also varied $H_*$ over $1.04,5,10$, with $C_f=3$, $\kappa=7/4$, $a=3/2$ and $b=5/4$. In 18 tests at criticality all 270 squared slacks were positive. Each constructed radius difference divided by $q^5$ lay within $10^{-4}$ of \eqref{seven} for these data with $J_6=0$.

\newpage
\sub{A linear example from optimal recovery}
The motivating problem compares a maximum of a penalized variance with a scaled improvement of a variance ratio. If the variance is $U$, the positive denominator is $D_{\rm obs}$, the baseline ratio is $b_0$ and the baseline denominator is $D_{\rm ref}$, the two values are $\max(U-b_0D_{\rm obs})$ and $D_{\rm ref}(\max U/D_{\rm obs}-b_0)$. The maximizers can give different observation paths. See \cite{p1} for the underlying recovery setting.

We give a local calculation conditional on the branch data in the supplement. It is independent of the four-dimensional family. In the six-dimensional observation space the input coefficients, rounded for display, are
\[
\begin{array}{rlrl}
\kappa&=6.2887046061,& b&=13.9326338476,\\
A&=288.7116247611,&a&=0.2740458892,\\
j&=-6.4306181165,&g\cdot D_1&=-1226642.74064.
\end{array}
\]
These give $H_*\simeq1109896.161138$, $J_6\simeq-1.0067\times10^8$ and
\[
R(H)\sim 1.291991458\times10^{-12}(H_*-H).
\]
To recover $D_1$ from unequal values, write $p=q+t_0q^3+t_1q^4+O(q^5)$. Then
\[
t_1=(V_{6,G}-V_{6,J}-4t_0V_4)/(6c),\quad
D_1=b_{4,G}-b_{4,J}-2t_0 b_2-t_1 k.
\]
This comparison uses equal values to compute the sign at equal radius. It does not compare the two optimizers at the same noise perturbation. The theorem assumes the local branches. Establishing global optimality for a particular recovery model is a separate question.

\sub{Scope and checks}
The comparison requires $A,a,b>0$. The three coefficients are defined for fixed branches. Appendix D.1 gives opposite signs for two ways of approaching zero transverse separation. The example concerns a constructed family and does not alter the sign calculation above.

The supporting-ball checks test feasibility. Appendix D.2 separately bounds the optimal value using a convex Lagrangian. In particular, a feasible positive difference by itself cannot certify a positive minimum.

\newpage
\appendix
\sect{Quantitative remainder bounds}\label{rates}
We give rates for fixed branch data. All constants below may depend on these data. In particular the estimates need not be uniform as a nonzero $j$ approaches zero. Put $\lambda=a^2/(2A)$. We prove
\begin{equation}\label{rate}
 Z(H,q)=\lambda\eps+qJ_6+q^2E+
 O(q^3+q|\eps|+\eps^2)
\end{equation}
for $H$ on either side of $H_*$. This refines \eqref{joint}.

\sub{Lower estimate at criticality}
Take $H=H_*$. Set $\delta=\N{Py-We}$ and $t_0'=Hb$ for $j<0$, $t_0'=0$ otherwise. By \eqref{pair}, $2W(W-e\cdot Py)\ge\delta^2-O(q^2)$. Consequently
\[
 y\cdot D-qJ_6\ge \frac a{2W}\delta^2-q\N{D_1}\delta+
 qj(t-t_0')-O(q^2).
\]
By \eqref{tbound} the signed term is bounded below by $-O(q^2)$. Restrict to $y\cdot D\le qJ_6+M_0q^2$, choosing $M_0$ larger than the maximum of the desired second-order lower coefficient over $0\le x\le l$. Outside this set the bound already holds. Completing the square gives $\delta=O(q)$ and, if $j\ne0$, $|t-t_0'|=O(q)$.

These rates give $O(q^3)$ errors in the expansion of \eqref{pair} and in \eqref{ysum}. Indeed, replacing $Py$ by $We$ in the term multiplied by $q^2$ costs $O(q^3)$, and the Taylor expansions of the two lengths are about $W,a>0$. For $j<0$ keep $q^2 j H C_f$ when bounding $qjt$ before replacing $t$ in $\Psi$. For $j=0$, projecting $t$ to $[0,Hb]$ changes it by $O(q)$. In all cases $\Psi$ has bounded derivative on the relevant compact interval. Integration therefore gives
\[
 Z(H_*,q)\ge qJ_6+q^2E-O(q^3).
\]

\sub{An upper construction with smaller losses}
Use the triple of Section 6 with two changes. Replace $qv^3$ in $G_0$ by $Kq^2$ and take $v=Mq$ everywhere else. For $j=0$ choose
\[
 t=\clip_{[4v/b,\,Hb-4v/b]}(t_*).
\]
The positive constants $K,M$ will be fixed in this order, before taking $q$ small. The clipping changes $t_*$ by $O(q)$.
\newpage
\sub{Order of the slack choices}
For clarity, first treat $v$ as independent in a small compact interval starting at zero. Expand in $q$ at fixed $v,t$, with $t\in[0,Hb]$ in the zero case. The formulas for the triple are analytic in $q$ after removal of the common factor in the directions, and $u_c\cdot n$ stays away from zero. All error bounds below are uniform in these auxiliary parameters.

\paragraph{Antipodal pairs.} For a pair involving the base, the slack $Hy_{is}\cdot u_i-\N{y_{is}}^2$ is
\[
 q^2(mWK+B(v,t))+O_K(q^3),
\]
where $m$ counts the base indices. Indeed the linear term vanishes by orthogonality and the base displacement is along $-e$. The remaining coefficient $B$ is bounded independently of $K$. Choose $K$ so $mWK+B\ge1$ for all such pairs. For two endpoint indices the expansion in Section 6 still gives a lower bound $2Wvq^2-O(q^3)$.

\paragraph{Positive pairs involving the base.} With $K$ fixed, $h_s\cdot e=O_K(q^2)$ and the component orthogonal to $n,e,f$ vanishes. For $j\ne0$ the two slacks are now
\[
 bq^3v/2+O_K(q^4).
\]
In fact the squared $e$ component and its product with $u_s\cdot e$ are both $O_K(q^4)$, and the $n,f$ expansions through degree three are unchanged. For $j=0$ the two slacks are
\[
 q^2(bt-t^2/H-v)+O_K(q^3),\qquad q^2v+O_K(q^3).
\]
On the clipped interval $bt-t^2/H\ge (b/2)\min(t,Hb-t)\ge2v$.

\paragraph{Positive endpoint pair.} For small $v<Hl^2/2$, the smaller slack remains $q^4v+O(q^5)$ by \eqref{mid}. Thus substituting $v=Mq$ and choosing $M$ large enough dominates all of the displayed errors simultaneously. Their constants were fixed independently of $M$. Decreasing $q$ afterwards enforces the bounds on $v$ and the nonempty clipping interval.

The $K$ displacement affects only $G_0$. In \eqref{achieve}, the effects of $v$ and of clipping are $O(q^2v)$, since in the clipped case $j=0$. The remaining Taylor errors are $O(q^3)$. This gives the matching upper estimate at criticality.

\newpage
\sub{A uniform first-order estimate off criticality}
For $H$ in a compact neighborhood of $H_*$ contained in $(1,\infty)$, write
\[
 w=\sqrt{H-1},\quad B(H)=A-aw,\quad
 J(H)=(n+we)\cdot D_1+Hb\min(j,0).
\]
We claim uniformly that
\begin{equation}\label{firstorder}
 Z(H,q)=B(H)+qJ(H)+O(q^2).
\end{equation}
For the lower bound use the first displayed inequality in Appendix A.1 with $W$ replaced by $w$, $J_6$ by $J(H)$, and subtract $B(H)$ on the left. The same completion of the square suffices. For the upper bound use the preceding feasible triple with $w$ in place of $W$. The feasibility calculation uses $H=1+w^2$ but nowhere requires $A=aw$. All direction expansions are unchanged. The constants $K,M$ can be chosen uniformly by compactness, since $w,b,a,l$ are bounded away from zero and all the remainder bounds above are uniform on this compact parameter set. For $j=0$ one may simply use $t=Hb/2$ here. In \eqref{achieve} the averaged support is $n+we+q(k'+tf)+O(q^2)$, with $k'\cdot D(0)=0$, and the midpoint correction is $O(q^2)$. This proves \eqref{firstorder}.

\sub{Transfer by convexity}
Let $h_1<h_2$ be $H,H_*$ in increasing order. By convexity the slope between them lies between the slopes on $[h_1-q,h_1]$ and $[h_2,h_2+q]$. On either interval \eqref{firstorder} gives a slope
\[
 B'(H_*)+O(|\eps|+q)=-\lambda+O(|\eps|+q),
\]
since $B''$ and $J'$ are bounded and division by $q$ costs one order in the remainder. Multiplication by $H-H_*$ proves \eqref{rate} using the critical estimates.

\paragraph{Consequences for the radius.} For $\eps>0$, in cases 1 and 2 of Corollary~\ref{radius} the respective absolute errors in the leading radius formulas are $O(\eps^2)$ and $O(\eps)$. Indeed after the indicated scaling and division by $\eps$ the errors are uniformly $O(\eps)$ and $O(\sqrt\eps)$ on bounded intervals. The limiting polynomials have simple positive roots, so moving by a sufficiently large multiple of the scaled error brackets the first loss of positivity. In case 4 there is a constant $c_0>0$ such that
\[
 R(H)\ge c_0\eps^{1/3}.
\]
For $q\le c_0\eps^{1/3}$ the cubic error is at most $C c_0^3\eps$ and the other errors are uniformly $o(\eps)$. Choose $C c_0^3<\lambda/2$. This is a lower bound only.

\newpage
\sect{The eighth-order test}\label{eighth}
We complete the proof of Theorem~\ref{eightthm}. Corollary~\ref{radius} covers the cases where $J_6$ or $E$ is the first nonzero coefficient.
\begin{proof}
At criticality replace $X,Y$ by their Taylor polynomials through degree six. By \eqref{lip}, $S(u)\le H_*$ for unit $u$. The triangle inequality bounds the change of every normalized objective by $O(q^4)$, and hence the change of the minimum by the same amount. The class of norms is unchanged.

The truncated minimum $\widehat Z$ is semialgebraic in positive $q$ near zero. Introduce the lengths as positive square roots, encode directions by multiplication by the lengths, and apply Lemma~\ref{balls}. Attainment at a specified value and absence of a smaller feasible value are first-order conditions over real polynomial inequalities. Projection and complementation preserve semialgebraicity \cite[Theorem 2.3]{coste}. Real coefficients are allowed.

Appendix A bounds $(\widehat Z-qJ_6-q^2E)/q^3$. If its lower and upper limits differed, the sets where it is above and below an intermediate level would be disjoint semialgebraic subsets of the positive line accumulating at zero. Each would have to contain an initial interval, since it is a finite union of points and intervals. This contradiction proves existence of the limit $J_8$. The truncation error disappears after division by $q^3$. Appendix A.5 transfers the expansion to moving $H$.

Under double cancellation put $q=s\eps^{1/3}$ and divide by $\eps$. Convergence to $\lambda+J_8s^3$ is uniform over bounded positive $s$. Bracketing the simple positive root proves the first assertion. For positive $J_8$ use positivity at criticality and inclusion of the norm classes. For zero $J_8$ take arbitrarily large bounded ranges of $s$.
\end{proof}
The argument gives a finite polynomial characterization, potentially expensive to evaluate. Matching through degree six can require the original values through degree eight, since their derivatives begin at degree two.

\newpage
\sub{A scalar formula for zero leading transverse separation}
Set $H=H_*$ and suppose $j=0$. Use moving parameters
\[
 m=(X+Y)/2,\quad u=m/\N m,\quad k_m=\N m/q,\quad
 \alpha=n\cdot D,\quad a_q=\N{PD},\quad e_q=-PD/a_q,
\]
\[
 B=f\cdot u/q,\quad C_q=Pu/q^2,\quad c_e=e_q\cdot C_q,\quad
 F_q=f\cdot D/q,\quad L=a_q/(2k_m).
\]
All extend analytically from the right to zero. Define
\begin{align*}
 r(t)&=Bt-t^2/(2H),\\
 U(t,x)&=(2-H)r(t)+HBt-HB^2/2-t^2+HW(c_e-x),\\
 Q(q,t)&=tF_q-\alpha r(t)-\frac{a_q}{2W}U(t,L/2),\\
 M(q)&=\min_{0\le t\le HB}Q(q,t).
\end{align*}
\begin{proposition}\label{explicit}
At criticality for $j=0$,
\begin{equation}\label{move}
 Z(H_*,q)=\alpha-Wa_q+q^2 M(q)+O(q^4).
\end{equation}
Writing $[q^i]$ for coefficient extraction gives
\[
 \boxed{J_8=[q^3](\alpha-Wa_q)+
 \left.\frac{d}{dq}Q(q,HB(q)s_*)\right|_{q=0},
 \qquad s_*=t_*/(Hb).}
\]
The critical remainder in \eqref{octic} improves to $O(q^4)$.
\end{proposition}
Indeed $Q(q,HBs)$ is a quadratic on the fixed interval $[0,1]$ with positive second derivative near zero by Section 5.1. Its optimizer is the clipped unconstrained minimizer and is Lipschitz in $q$. Bounding the change of the minimum between changes of objective at the new and old optimizers gives the stated derivative with an $O(q^2)$ error in the linear expansion of $M$, even at a clipping transition. It remains to prove \eqref{move}.

\sub{Lower estimate}
Use the paired segment directions of Section 5, now with $0\le x\le L$. Normalizing $u\mp q^2(x/L)D/(2k_m)$ gives
\begin{align*}
 n\cdot u_\pm&=1-q^2B^2/2+O(q^4),\qquad f\cdot u_\pm=qB+O(q^3),\\
 Pu_\pm&=q^2(C_q\pm xe_q)+O(q^4).
\end{align*}
These estimates use $f\cdot D=qF_q$. Write the average support as $y=(1-q^2\rho)n+qt f+p$ with $p=Py$. As in Section 5, $\rho,t$ are bounded and $-O(q^2)\le t\le HB+O(q^2)$.
\newpage
For either support put $h=g_{u_\pm}-g_n$. Its $n$ component is $O(q^2)$. Use $h\cdot u_\pm\ge\N h^2/(2H)$ and complete the square:
\[
 Ph\cdot Pu_\pm-\N{Ph}^2/(2H)\le H\N{Pu_\pm}^2/2=O(q^4).
\]
Averaging and using concavity in $h\cdot f/q$ gives $\rho\le r(t)+O(q^2)$. Next set $w=HPu_-/2$. By \eqref{pair},
\[
 \N{p-w}^2\le W^2+q^2\big((2-H)\rho+HBt-HB^2/2-t^2\big)+O(q^4).
\]
Bounding $e_q\cdot p$ by $e_q\cdot w+\N{p-w}$ and expanding the square root gives
\[
 y\cdot D\ge\alpha-Wa_q+q^2\left(tF_q-\alpha\rho
 -\frac{a_q}{2W}\left[U(t,x)+(2-H)(\rho-r(t))\right]\right)-O(q^4).
\]
The coefficient of $\rho$ inside the parentheses tends to $-aH/(2W)<0$. Replace $\rho$ by $r(t)$ and clip $t$ to $[0,HB]$ at cost $O(q^4)$ in the objective. The dependence on $x$ is additive and independent of $t$. Minimizing in $t$ and averaging in $x$ replaces $x$ by $L/2$ and proves the lower estimate in \eqref{move}.

\sub{Matching upper estimate}
Fix $K$ and then $N$ sufficiently large as below. Put $v=Nq^2$, $L_0=1+|H-2|/(2W)$ and clip the minimizer of $Q$ to $[4v/B,HB-4v/B]$, obtaining $t$. Use
\begin{align*}
 G_0&=n+(W-Kq^2)e_q,\\
 G_s&=n_s n+qt f+
 \left[W+q^2\left(\frac{U(t,0)}{2W}+HL\min(0,s)-L_0v\right)\right]e_q,
 \quad s=\pm1.
\end{align*}
Set $(n_++n_-)/2=1-q^2(r(t)-v)$ and $u\cdot(G_+-G_-)=q^4(HL^2/2-v)$. Then $n_+-n_-=O(q^4)$. All errors below are uniform with $v$ initially independent and small.

\paragraph{Antipodal constraints.} Pairs involving the base have slack $q^2(m_0WK+O(1))+O_K(q^4)$, with $m_0$ the number of base indices. The bounded term is independent of $K$. For two endpoints the slack in the convention of Section 6 is
\[
 q^2\{HWL[i-\min(0,i)-\min(0,s)]+(2WL_0+H-2)v\}+O(q^4).
\]
This follows from the component expansions above. The $f$ error is multiplied by $qt$.

\newpage
\paragraph{Positive constraints.} For pairs involving the base the two slacks are $q^2(Bt-t^2/H-v)+O_K(q^4)$ and $q^2v+O_K(q^4)$. The displacement outside $n,f$ is $O_K(q^2)$ and has scalar product $O_K(q^4)$ with the direction. For the endpoint pair, $h=G_+-G_-=HLq^2e_q+O(q^4)n$. Thus $(u_\pm-u)\cdot h=\pm HL^2q^4+O(q^6)$ and the smaller slack is $q^4v+O(q^6)$.

Choose $K$ for the base antipodal group, then $N$ to dominate the remaining errors as in Appendix A.3. Formula \eqref{achieve} subtracts $q^2 k_m(HL^2/2-v)$, leaving $a_qHL/4$ inside the second-order coefficient from the net endpoint correction. Clipping and the remaining slack cost $O(q^4)$, proving \eqref{move}.

\sub{An explicit transition}
Use Section 8.1 with $j=C_e=F=k_1=0$. Replace $-4q^2n$ in the braces by $7q^2n/12$, add $\beta q^3 f$ to both observations and add $d q^6n$ to the second, denoted by $Y_d$. Then
\[
 B=1+\beta q+O(q^2),\quad L=1/2+O(q^2),\quad c_e=F_q=0,\quad
 a_q=1,\quad \alpha=1+7q^2/12+dq^3.
\]
The quadratic has minimizer $4B/3+O(q^2)$. Substitution gives
\[
 M=1/4-5B^2/6+O(q^2),\qquad J_6=E=0,\qquad
 \boxed{J_8=d-5\beta/3}.
\]
This shows sharpness of the exponent in Appendix A.5. For $d<5\beta/3$,
\[
 R(2-\eps)=[2(5\beta/3-d)]^{-1/3}\eps^{1/3}+O(\eps^{2/3}).
\]
The error follows by bracketing the simple root as in Appendix A.5, using the $O(q^4)$ critical remainder. For $d>5\beta/3$ the interval persists. At equality the fourth-order remainder gives $R(H)\ge c\eps^{1/4}$ for some $c>0$ by the same dominance argument.

\paragraph{Scope.} For $j\ne0$ the two $f$ components can differ at order $q^2$. Appendix C treats that case separately. Theorem~\ref{eightthm} still guarantees existence. The recovery example in Section 8.2 remains in the linear regime.

\paragraph{Reproduction.} In 135 further critical tests we varied $\beta\in\{-3,0,3\}$, $d-5\beta/3\in\{-1,0,1\}$ and $q\in\{10^{-16},10^{-24},10^{-32}\}$, adding $q^4 F f$ to $Y_d$ with $F\in\{-3,-1,0,2,4\}$. Only $F=0$ is used in the boxed transition above. The other values test clipping, including both transitions. All 2,025 squared slacks were positive. The script tests feasible supports, not optimality.
\newpage
\sect{An interval formula for nonzero separation}\label{nonzero}
Fix $H=H_*$ and $j\ne0$. Retain $m,u,k_m,\alpha,a_q,e_q,B,C_q,c_e,L$ from Appendix B.1, but replace $F_q$ by $J=f\cdot D$ without dividing by $q$. Set
\[
 \eta=\operatorname{sign}(j),\qquad d=(1-\eta)/2,\qquad
 c=PC,\qquad c_\parallel=e\cdot c,\qquad
 w=\begin{cases} b^2/W& j>0,\\ Wb^2& j<0.\end{cases}
\]
Here $d$ is a binary index, unrelated to the perturbation in Appendix B.4. Define
\begin{align*}
 t_q&=dHB,\qquad r_q=dHB^2/2,\\
 z_q&=\frac{(2-H)r_q+HBt_q-HB^2/2-t_q^2+HW(c_e-L)}{2W},\\
 \gamma&=\frac{H(dH-1)bjl}{2Wa},\\
 P_*&=-\frac H{4b}\left(\N c^2-\operatorname{dist}(\eta c_\parallel,[0,w])^2\right),\\
 A_0(q)&=\alpha(1-q^2r_q)+Jqt_q-a_q(W+q^2z_q)-q^2k_m HL^2/2 .
\end{align*}
\begin{theorem}\label{nz}
For each fixed $j\ne 0$,
\[
 Z(H_*,q)=A_0(q)+q^3\left(|j|P_*-a\gamma\right)+o(q^3).
\]
In particular,
\[
 \boxed{J_8=[q^3]A_0(q)+|j|P_*-a\gamma.}
\]
\end{theorem}
The distance uses a single real interval. Its width changes with the sign because the base normalization is imposed on the original supports. The proof uses the complementary supports for one sign only. No uniformity as $j\to0$ is asserted.

\paragraph{Endpoint variables.} Write $s=+1$ for $X$, $s=-1$ for $Y$, with unit directions $u_s$. Let $G_0,G_s$ be the supports from Lemma~\ref{balls}. Put
\[
 h_s=\eta\{G_s-G_0-dH(u_s-n)\},\quad
 \Delta h=h_+-h_-,\quad \bar h=(h_++h_-)/2 .
\]
These are displacements of the supports of $S$ for $d=0$ and of $H\N\cdot-S$ for $d=1$. The positive-sign inequalities are unchanged as a pair under this substitution. Indeed replacing a difference $h$ by $H(u_i-u_k)-h$ exchanges the two squared slacks.

\newpage
\sub{Reduction to one endpoint}
In particular
\[
 \N{h_s}^2/(2H)\le\min(-n\cdot h_s,u_s\cdot h_s),\quad
 \N{\Delta h}^2/(2H)\le\min(u_+\cdot\Delta h,-u_-\cdot\Delta h).
\]
We have $h_s=O(q)$ and $\Delta h=O(q^2)$. Direct normalization of $u-sq^2D/(2k_m)$ gives, with $p=jl/a$,
\begin{align*}
 Pu_s&=q^2(C_q+sLe_q)+O(q^4),\\
 f\cdot u_s&=qB-sq^2 JL/a_q+O(q^3),\\
 n\cdot u_s&=1-q^2B^2/2+sq^3bp+O(q^4).
\end{align*}
Also $\bar u=u+O(q^4)$ for $\bar u=(u_++u_-)/2$ and $u\cdot(u_+-u_-)=O(q^6)$, by subtracting the squared distances to $u$. Using the endpoint inequality at $s=-\eta$ yields
\begin{align}
 \eta u\cdot\Delta h
 &\le q^4HL^2/2-\frac{\N{\Delta h-HLq^2e_q}^2}{2H}
       -q^2(JL/a_q) f\cdot\Delta h+O(q^5).\label{nzpair}
\end{align}
The error improves to $o(q^5)$ when $\Delta h-HLq^2e_q=o(q^2)$, because the missing $P$ component is $O(q^4)$.

Write $y=(G_++G_-)/2$, $h_t=h_\eta$ (target) and $h_o=h_{-\eta}$. The objective is $y\cdot D-k_m u\cdot(G_+-G_-)/q^2$. Combining the $f$ term in \eqref{nzpair} with $\eta J f\cdot\bar h$ gives exactly $|J|f\cdot h_t$, since $k_m L/a_q=1/2$.

\paragraph{Localization.} Put $m_h=\N{h_t}$. The base inequalities give
\[
 m_h^2/H\le (u_\eta-n)\cdot h_t=qB f\cdot h_t+O(q^2 m_h),
 \qquad |n\cdot h_s|=O(q(m_h+q^2)).
\]
In $y$ the errors relative to $1-q^2r_q$ and $qt_q$ in the $n,f$ components are therefore $O(qm_h+q^3)$ and $O(m_h+q^2)$, respectively. Completing the square in $\N y^2\le H y\cdot u_-$ as in Appendix B.2 gives
\[
 e_q\cdot y\le W+q^2z_q+O(qm_h+q^3).
\]
Here $\N{Py-HPu_-/2}$ is bounded by expanding its squared bound about $W^2$.

\newpage
For a minimizing triple, the preceding estimates give
\[
 Z\ge A_0(q)+|J|f\cdot h_t+
 \frac{k_m}{2Hq^2}\N{\Delta h-HLq^2e_q}^2-O(qm_h+q^3).
\]
The coefficients of $A_0$ through degree two are $0,J_6,E$ by substitution in Section 3. Thus $Z=A_0+O(q^3)$ by Appendix A. Since $|J|$ stays positive, $m_h^2\le O(q^2m_h+q^4)$, so
\[
 h_s=O(q^2),\quad f\cdot h_t=O(q^3),\quad
 \Delta h=HLq^2e_q+O(q^{5/2}).
\]
In particular $f\cdot h_o=o(q^2)$ and $n\cdot h_s=o(q^3)$. Now the averaged $n,f$ errors are $o(q^3),o(q^2)$. In the squared bound on $\N{Py-HPu_-/2}$ the extra cubic term is $H(-bp+t_0p)q^3$, where here $t_0=dHb$. It comes from $n\cdot u_-$ and $f\cdot u_-$. Hence
\[
 e_q\cdot y\le W+q^2z_q+q^3\gamma+o(q^3),\qquad
 Z\ge A_0(q)-q^3a\gamma+|J| f\cdot h_t+o(q^3).
\]
Moreover the first bound is saturated to $O(q^3)$ by the objective estimate, since all discarded deficits are nonnegative. The component of $Py$ orthogonal to $e_q$ is $O(q^{3/2})$ by the same squared bound.

\sub{What the base permits}
Along a subsequence let $Ph_t/q^2\to x$ and $f\cdot h_t/q^3\to P_t$. Then $Ph_o/q^2\to x-\eta Hl e$. The base inequalities at the target give
\[
 bP_t\ge \N x^2/H-(c+\eta le)\cdot x.
\]
The other endpoint strengthens this. Set $T_s=u_s\cdot h_s/q^4$. From the exact objective and saturation above, $\eta u\cdot\Delta h/q^4\to Hl^2/2$ (the $f$ difference is $o(q^2)$). Expanding $T_\eta-T_{-\eta}$ gives
\[
 T_\eta-T_{-\eta}\to 2\eta l e\cdot x-Hl^2/2 .
\]
Using $T_{-\eta}\ge\N{h_o}^2/(2Hq^4)$ and $-n\cdot h_t\ge\N{h_t}^2/(2H)$ therefore yields
\begin{equation}\label{target}
 bP_t\ge \N x^2/H-c\cdot x+\max(0,-\eta l e\cdot x).
\end{equation}

\newpage
\sub{The interval from antipodal constraints}
Let $z=z_q|_{q=0}$, $z_s=z+sHl/2$, $t=dHb$, $r=dHb^2/2$, and $y_0=\eta e\cdot x$. The endpoint $e_q$ components are $W+q^2z_s+o(q^2)$ by localization. The base component is $W+q^2z_b+o(q^2)$ with
\[
 z_b=z_\eta-dH(c_\parallel+\eta l)-y_0 .
\]
The components in $\{n,f,e_q\}^\perp$ have squared length $o(q^2)$ at all three points. Apply the antipodal inequality with the base as either index. Dividing by $q^2$ and passing to the limit gives $z_b\le0$ and, for both $s$,
\[
 W(z_b+z_s)\le (2-H)r/2-t^2/4+
 H\min(0,-b^2/2+bt/2+W(c_\parallel+sl)).
\]
In fact the average of the base and endpoint has $n,f$ components $1-q^2r/2+o(q^2),qt/2+o(q)$, which gives these two bounds directly.

Put $v_0=\eta c_\parallel$. The largest lower bounds on $y_0$ from the three groups are
\[
\begin{array}{c|ccc}
 & (0,0)&(0,s)&(s,0)\\ \hline
 j>0 & H(v_0-w/2)/2 & H(v_0-w/2)&0\\
 j<0 & H(v_0-w/2)/2 & 0&H(v_0-w/2)
\end{array}
\]
Thus $y_0\ge\max(0,H(v_0-w/2))$. The last term of \eqref{target} vanishes. Minimizing its remaining right side gives
\[
 x_\perp=H(c-c_\parallel e)/2,\qquad
 y_*=\max(0,Hv_0/2,H(v_0-w/2)).
\]
Completing the square gives precisely $P_t\ge P_*$. Every subsequential limit satisfies this bound, proving the lower half of Theorem~\ref{nz}.

\sub{Realizing the minimum}
We first work strictly above the lower constraint on $y_0$. Choose $x=x_\perp+\eta(y_*+\tau)e$ with $\tau>0$, put $x_o=x-\eta Hl e$, and choose
\[
 R_t=\N x^2/(2H)+\tau,\quad R_o=\N{x_o}^2/(2H)+1,\qquad
 T_t=\N x^2/(2H)+\max(0,\eta l e\cdot x)+\tau .
\]
Set $T_o=T_t-2\eta l e\cdot x+Hl^2/2$. Both $T$ values strictly exceed their corresponding squared lengths divided by $2H$.
\newpage
For $s=\eta,-\eta$ use indices $t,o$ respectively and write $x_t=x$. Define
\[
 p_i=(T_i+R_i-(c+sl e)\cdot x_i)/b,\qquad
 h_i=q^2 x_i+q^3p_i f-q^4R_i n,\quad i=t,o .
\]
Adjust only the $n$ component of $h_o$ to enforce
\[
 \eta u\cdot\Delta h=q^4\left(HL^2/2-q(jl/a)\eta(p_t-p_o)-q\tau\right).
\]
This adjustment is $O(q^5)$ because the chosen difference of the $T$ values makes the fourth-order coefficients agree. The four positive base inequalities now hold strictly at order four. For the positive endpoint pair, \eqref{nzpair} before discarding the error is the inequality on the active side. Its square penalty is $O(q^6)$ since $\Delta h-HLq^2e_q=O(q^3)$, and its direction error is $O(q^6)$. Thus the active slack is $q^5\tau+O(q^6)$, and the other slack has positive leading coefficient $Hl^2$ at order four.

Choose $G_0$ with $n,f$ components $1,0$ and set
\[
 PG_0=(W+q^2z_q+q^3(\gamma-\tau))e_q-dH P\bar u-\eta P\bar h .
\]
Recover $G_s=G_0+dH(u_s-n)+\eta h_s$. Antipodal pairs involving the base are strict at order two by the choice of $x$. For endpoint pairs the order-two slack divided by $HWl$ has coefficient $i-\min(0,i)-\min(0,s)$ as in Section 6. Only $(i,s)=(-,+)$ has zero coefficient. For that pair $Py$ is exactly the prescribed multiple of $e_q$, so the same expansion that gave $\gamma$ yields slack $2W\tau q^3+O(q^4)$. This verifies all constraints.

Finally the objective is
\[
 A_0(q)+q^3\big(-a\gamma+|j|p_t+(a+\kappa)\tau\big)+O_\tau(q^4).
\]
Take the upper limit at fixed $\tau$, then send $\tau$ to zero. By construction $p_t\to P_*$. This proves Theorem~\ref{nz}.

\paragraph{Numerical check.} Take orthonormal $n,e,f,z_4$ and $m=q(n+qf+q^2(c_\parallel e+z_4))$, $D=Wn-e+jf$, $X,Y=m\mp q^3D/2$. Here $J_8=-jdH/2-\gamma+|j|P_*$. The supplement checks 180 triples at three scales with $\tau=q^{1/4}$, including both signs and both interval boundaries. All 2,700 squared slacks were positive. The proof uses successive limits and does not require this particular numerical schedule.

\newpage
\sect{Varying the separation and testing the minimum}\label{vary}
Use the moving quantities of Appendix B with $H=H_*$ fixed. Allow $J=f\cdot D$ to vary and use $F_q=J/q$ in $Q$. The midpoint and separation at each $q$ suffice. Assume $B,k_m,a_q$ are bounded above and bounded away from zero, $C_q,J$ are bounded, $n\cdot u>0$, and $\alpha-Wa_q=O(q)$ with a uniform constant.

\begin{proposition}\label{uniform}
Under these bounds, uniformly at criticality,
\[
 Z=\alpha-Wa_q+q^2\min_{0\le t\le HB}Q(q,t)+O(q^3).
\]
For $|J|\le K_0q$ with fixed $K_0$, the error improves to $O_{K_0}(q^4)$.
\end{proposition}
\begin{proof}
For bounded $J/q$ the proof of \eqref{move} applies pointwise. Its estimates use only the indicated bounds, including the bounded derivative in $t$ for clipping. They do not differentiate the data. In particular the constants in Appendix B.3 can be chosen on compact ranges.

For general bounded $J$, the paired directions at fraction $x/L$ satisfy
\[
 f\cdot u_\pm=qB\mp q^2 xJ/a_q+O(q^3),\quad
 n\cdot u_\pm=1-q^2B^2/2+O(q^3).
\]
The $P$ expansion of Appendix B.2 is unchanged. The second-order $f$ errors cancel in the average, giving $-O(q^2)\le t\le HB+O(q^2)$ by the argument of \eqref{tbound}. In the estimate of $\rho$ each individual $f$ error costs at most $O(q^3)$ before division by $q^2$, since the support increments are $O(q)$. Thus $\rho\le r(t)+O(q)$. The square completion for $p$ incurs an $O(q^3)$ error, and the coefficient of $\rho$ stays strictly negative. Clipping costs at most $O(q^2(1+|J|/q)q^2)=O(q^3)$ in the comparison. Averaging proves the lower bound.

For the upper bound choose $K_0$ larger than a uniform bound on $|\partial_t(Q-tJ/q)|$ over the allowed intervals. When $|J|>K_0 q$ the minimizing endpoint is $0$ for positive $J$ and $HB$ otherwise. Use the construction of Appendix A.2--A.3 with $b,a,e,l,C_e,C_f,j,T$ replaced by $B,a_q,e_q,L,c_e,0,J,0$. In particular the base loss is $Kq^2$ and $v=Mq$. The direction remainders have the required orders by normalization of $u\mp q^2D/(2k_m)$.
\newpage
The positive base slacks for either sign are $Bq^3v/2+O_K(q^4)$ and the smaller positive endpoint slack is $q^4v+O(q^5)$. These estimates are uniform down to $J=0$ on each separate construction because the identity for $d,d'$ in Section 6 involves no division by $J$. The antipodal expansions have uniform bounded remainders by the same argument. Choose $K$ and then $M$ as in Appendix A.3. Substitution in \eqref{achieve} gives $q^2Q$ at the selected endpoint plus $\alpha-Wa_q$ up to $O(q^3)$, since $J$ is bounded and the two opposite second-order $f$ displacements cancel. This completes the proof.
\end{proof}

\sub{A sign reversal from interchanging limits}
Let $n,e,f,z_4$ be orthonormal. Set $H=2$ and
\[
 m=q(n+qf+q^2z_4),\quad D=(1-\nu q^2)n-e+jf,\qquad
 X,Y=m\mp q^3D/2 .
\]
Take equal values $q^3/3$. For every fixed $j>0$, Theorem~\ref{main} gives $Z/q^2\to3/4-\nu$. Along $j=\xi q$, uniformly for bounded $\xi$, Proposition~\ref{uniform} gives
\[
 \frac Z{q^2}=\frac34-\nu+
 \min_{0\le t\le2}\left((\xi-2)t+\tfrac34t^2\right)+O(q^2).
\]
Indeed $B=1+O(q^2)$, $c_e=0$ and $L=1/2+O(q^2)$. The minimizer is $\clip_{[0,2]}((4-2\xi)/3)$. The extra term is
\[
 \begin{cases}
 2\xi-1,&\xi\le-1,\\
 -(\xi-2)^2/3,&-1\le\xi\le2,\\
 0,&\xi\ge2 .
 \end{cases}
\]
For $\nu=1/2$ this gives the two distinct limits
\[
 \boxed{\lim_{j\downarrow0}\lim_{q\downarrow0}\frac{Z}{q^2}=\frac14,
 \qquad \lim_{q\downarrow0,\ j=q}\frac{Z}{q^2}=-\frac1{12}.}
\]
In the diagonal family the leading $f$ separation vanishes and the next coefficient is one. The example contradicts a uniform application of the fixed positive formula, while agreeing with Appendix B. A negative minimum gives at least one norm that reverses the sign. It does not imply reversal for every norm.

\newpage
\sub{Direct enclosures at finite scale}
The checks of Sections 8 and Appendices A--C concern feasible triples. To test the minimum itself we use a separate convex calculation. Eliminate the two base equalities of Lemma~\ref{balls} in the orthonormal frame $n,e,f,z_4$. The vector $x$ of remaining support coordinates has ten components. Write the normalized objective as $c^\top x$ and the fifteen constraints as
\[
 g_i(x)=\N{A_ix+b_i}^2-H^2\le0 .
\]
The data come directly from the observation vectors. For a feasible trial $x$ and nonnegative multipliers $\mu_i$ set $\mathcal L(x)=c^\top x+\sum_i\mu_i g_i(x)$. Then
\[
 \boxed{\mathcal L(x)-2H\N{\nabla\mathcal L(x)}_1\le Z\le c^\top x.}
\]
Indeed, each support has length at most $H$ by \eqref{lip}. Thus any two feasible vectors differ by at most $2H$ in each coordinate. Apply the tangent inequality to the convex Lagrangian at $x$ and evaluate it at a minimizer. The enclosure does not assume exact stationarity or strong duality.

The solver starts with Euclidean supports and follows a logarithmic barrier by damped Newton steps. Rounded trial points and nonnegative multipliers are rechecked using 480-bit ball arithmetic. The verifier rejects any undecided slack or bracket wider than $10^{-8}q^3$. No expansion coefficient enters the optimization.

\paragraph{Fixed signs.} In the family at the end of Appendix C we used $W\in\{1/2,1,2\}$, $j=\pm1$, and $c_\parallel\in\{-2,0,1,2\}$. In the moving family of Appendix D.1 we set $\nu=0$ and used $\xi\in\{-3,-1,0,1,2,3\}$. The table bounds the maximum absolute deviation of the entire scaled bracket from the predicted limit, rounding upwards.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Quantity tested & Cases per scale & $q=10^{-3}$ & $q=10^{-6}$\\ \midrule
$(Z-qJ_6-q^2E)/q^3$ versus $J_8$ & 24 & $0.014$ & $1.4\,10^{-5}$\\
$Z/q^2$ versus the moving limit & 6 & $3.3\,10^{-6}$ & $3.3\,10^{-12}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Sign check.} Two additional runs used $\xi=1,\nu=1/2$. At $q=10^{-6}$ the bracket for $Z/q^2$ lies inside
$[-0.083333333335,-0.083333333334]$. Both scales exclude zero. These finite tests support the calculations for the specified inputs only. The limiting assertions follow from the proofs.

\newpage
\section*{\color{ink}Reproducibility and disclosures}
The source ZIP contains scripts and data in \texttt{anc/}. We used Python 3.12, NumPy 2.3.5, python-flint 0.9.0 and SciPy 1.17.0. With these installed, run \texttt{python anc/replay.py} from the extracted root. The driver runs the checks in a temporary copy and compares tables and logs byte for byte with the archived outputs.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llr}
\toprule
Calculation & Script & Cases\\ \midrule
Table 1 & \texttt{verify.py} & 54\\
Nonunit parameters & \texttt{stress.py} & 18\\
Quantitative remainder & \texttt{rate.py} & 243\\
Zero leading separation & \texttt{octave\_test.py} & 135\\
Nonzero separation & \texttt{nonzero.py} & 180\\
Rotating direction & \texttt{rotate.py} & 180\\ \midrule
Finite minima & \texttt{bracket.py} & 60\\
Sign reversal & \texttt{sign.py} & 2\\
\bottomrule
\end{tabular}
\end{center}

The first six rows test 810 constructed triples against 12,150 ball inequalities. The last two rows use separate minimizations. The script \texttt{audit.py} checks reported bounds against the saved enclosures. An optional longer calculation derives the inputs to Section 8.2 from archived branch data. The analytical results do not rely on numerical extrapolation.

\paragraph{Use of artificial intelligence.} ChatGPT was used extensively to develop the mathematical arguments, draft the manuscript and generate and run the verification code. The numerical checks are internal. The proof and software have not undergone independent review.


\begin{thebibliography}{9}\small
\bibitem{lg} A. Luner and B. Grimmer. Performance estimation for smooth and strongly convex sets. \href{https://arxiv.org/abs/2410.14811v3}{arXiv:2410.14811v3}, 2026.
\bibitem{pol} E. S. Polovinkin. Strongly convex analysis. \emph{Sbornik: Mathematics} \textbf{187} (1996), 259--286. \href{https://doi.org/10.1070/SM1996v187n02ABEH000111}{doi:10.1070/SM1996v187n02ABEH000111}.
\bibitem{p1} A. Sadahiro. When two states cease to suffice in optimal recovery with an unknown noise radius. \href{https://hexagonmath.org/2612.08513v1}{Hexagon 2612.08513v1}, 2026. \href{https://doi.org/10.5281/zenodo.25664078}{Companion software}.
\bibitem{coste} M. Coste. \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf}{An Introduction to Semialgebraic Geometry}, Theorem 2.3.
\end{thebibliography}
\end{document}